\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\hypersetup{pdftitle={Mean exceedance for Bernoulli sums with five equal exceptional weights},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Bin}{\operatorname{Bin}}

\newcommand{\file}[1]{\nolinkurl{#1}}
\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont Mean exceedance for Bernoulli sums with five equal exceptional weights\par}
\vspace{10pt}
{\large Robert Barritz\par}
\vspace{4pt}
{\small\bfseries Prepared with substantive AI assistance\par}
\vspace{7pt}
{\small Preprint \textperiodcentered\ Version 1 \textperiodcentered\ 1 November 2026\par}
\end{center}

\begin{abstract}
Let $n\ge1$, let $a,b\ge0$ satisfy $5a+nb=1$, and let
$U\sim\Bin(5,p)$ and $V\sim\Bin(n,p)$ be independent.
We give a candidate proof that $\Pp[aU+bV\ge p]\ge p$ for
$0\le p\le1/3$, with the strict exceedance event allowed for
$0<p<1/3$. Both weight orderings are included. A capacity reduction
leaves six conditional binomial tails. Adjacent reflection alone fails
at genuine capacity points; a weighted comparison of two tails,
proved by rigorous normal approximation and rational Gaussian bounds,
replaces it. A conditional-mixture estimate treats bounded weight
ratios. These arguments cover every $n\ge200$ and leave an explicitly
complete finite calculation of 605,963 endpoints. The result extends
earlier small-multiplicity candidate results; it does not resolve the
general weighted conjecture.
\end{abstract}

\noindent\textbf{Assurance status.}
The main result is provisional: a written argument, rigorous rational
bounds and a complete exact finite calculation support it, with
participating AI checks at the scopes recorded in the supplement.
Its analytic arguments and inherited candidate inputs have not received
complete qualified-human or formal verification, and no qualified human
mathematical examination of this new result is recorded. Two separately written finite implementations have completed the
full reduced-domain calculation with matching exact results. The result
should therefore not be treated as established; complete verification
of the load-bearing arguments and appropriate critical examination
remain necessary. Claude provided substantive review of a preceding draft
and a focused review of the subsequent revisions. The supporting record
identifies those reviewed editions and the affected checks on this
corrected edition. No publication is reported.

\section{Introduction and statement}

Milojevi\'c and Sudakov~\cite{ms} conjecture that a normalized
weighted sum of independent Bernoulli$(p)$ variables exceeds its mean
with probability at least $p$ whenever $0\le p\le1/3$.
Their connection to a restricted Manickam--Mikl\'os--Singhi problem
gives a very-small-bias result and a conditional route to the full
conjecture. The question and some isolated-bias results also appear
in the First Proof second-batch report~\cite{firstproof}.
The present paper treats a special family with two weight values.

\begin{theorem}\label{thm:main}
Let $n\ge1$ be an integer and let $a,b\ge0$ satisfy $5a+nb=1$.
For independent $U\sim\Bin(5,p)$ and $V\sim\Bin(n,p)$,
\begin{equation}\label{eq:main}
 \Pp[aU+bV\ge p]\ge p\qquad(0\le p\le1/3).
\end{equation}
For $0<p<1/3$, one also has $\Pp[aU+bV>p]\ge p$.
\end{theorem}

This is a candidate theorem with the assurance status stated above.
The word ``exceptional'' identifies a class of five coordinates;
it does not assert that $a>b$. The other class has arbitrary size,
so the new positive unequal cases begin with class sizes five and five
and include arbitrarily large supports.

Earlier papers treat one, two, three and four equal exceptional
weights~\cite{k1,k2,k3,k4}. Those results, their assurance limits and
their priority are retained. Exchanging the two classes supplies the
cases $n\le4$ of Theorem~\ref{thm:main}. Their routine union with
the new case gives the following useful summary.

\begin{corollary}\label{cor:smallclass}
For a normalized nonnegative two-valued weight vector, if one of its
positive weight classes has multiplicity at most five, the candidate
mean-exceedance comparison holds throughout $0\le p\le1/3$, with
strict exceedance for $0<p<1/3$.
\end{corollary}

The union in Corollary~\ref{cor:smallclass} is attributed context,
not a second new mechanism. Equal weights and zero weights use the
equal-binomial input stated below.

The capacity, propagation and complementary-reflection architecture
is inherited from the earlier notes. Two changes matter here.
First, a minimizing raw threshold can exceed the number $n$ of
ordinary coordinates. Second, the adjacent-tail comparison used in
the four-exceptional argument fails. The new analytic step is a
particular weighted comparison of the first two conditional tails,
with an explicit binomial approximation error. Normal approximation,
Taylor's theorem and Cantelli's inequality are classical tools;
the contribution is this controlled comparison and its complete
five-exceptional application.

The proof proceeds as follows. Section~\ref{sec:capacity} reduces
arbitrary real weights and biases to rational capacity endpoints.
Section~\ref{sec:reflection} derives the weighted target and explains
why adjacent reflection is insufficient. Sections~\ref{sec:mixture}
and~\ref{sec:normal} cover an unbounded range by two complementary
normal-approximation arguments. Section~\ref{sec:finite} defines the
remaining finite universe, its exact predicate and the bridge back
to the original theorem. The rational Gaussian bounds are made
inspectable in Appendix~\ref{app:constants}.

The source search found no exact predecessor at its bounded scope,
but no first-result or exhaustive priority claim is made. In particular,
Perrin--Redside~\cite{perrin} has not been read in full, and the
required searches of both aiXiv services retain partial coverage.
The supplement records original versions, examined statements,
deduplication and remaining source actions.

\section{Capacity endpoints and propagation}\label{sec:capacity}

We first record the equal-weight input at its actual inherited status.
Appendix A of~\cite{k4} gives a candidate proof, using Doerr's estimates
and 234 exact critical-bias comparisons, that
\begin{equation}\label{eq:equal}
 \Pp[\Bin(N,p)>Np]\ge p
 \quad(N\ge1,\ 0<p<1/3),
\end{equation}
with its non-strict closed-endpoint consequence. This paper does not
freshly re-prove that imported candidate argument. It covers original
equal/zero-weight cases and the zero-weight faces of the minimization
below. 

For an increasing event $A\subseteq\{0,1\}^{n+5}$, write
$h(u)=\Pp_u(A)$ for its product-measure probability.

\begin{lemma}[Propagation]\label{lem:propagation}
If $h(t)\ge t$ for some $0<t<1$, then $h(u)\ge u$ for
$t\le u<1$.
\end{lemma}
\begin{proof}
The product-variance inequality and the pivotal-coordinate derivative
give
\[
 h(u)(1-h(u))\le u(1-u)\sum_i\Pp_u(i\text{ is pivotal})
                  =u(1-u)h'(u).
\]
Thus, whenever $0<h(u)<1$, the derivative of
$\log(h(u)/(1-h(u)))-\log(u/(1-u))$ is nonnegative.
Integrate from $t$. Constant events and limiting values cause no
problem.
\end{proof}

Fix an original bias $0<\alpha<1/3$ and an original normalized
weight vector consisting of five $a$'s and $n$ $b$'s.
If a coordinate exceeds $\alpha$, its success alone proves the strict
comparison. Otherwise every singleton belongs to the losing family
$D$ of subsets of original weight at most $\alpha$.
Minimize the maximum weight of a member of $D$ over the nonnegative
normalized simplex. Averaging within each coordinate class preserves
$D$ and cannot increase this convex objective. If $r_i$ is the largest
ordinary-coordinate count in a losing set with $i$ exceptional
coordinates, an omitted row means that no such losing set exists.
The symmetric objective is
\begin{equation}\label{eq:capacity}
 F(\rho)=\max_{i:r_i\ge0}\frac{i\rho+r_i}{n+5\rho},
 \qquad 0\le\rho\le\infty.
\end{equation}
Here $r_i\in\{0,\ldots,n\}$, and $\rho$ is the ratio of the
minimizing weights, not necessarily the original $a/b$.
The minimum $t$ satisfies $0<t\le\alpha$: singletons make it
positive, and the original vector is a feasible choice.

At $\rho=0$, the nonzero weights are $n$ equal weights, so
\eqref{eq:equal} applies. At $\rho=\infty$, they are five equal
weights, and the same input applies. More specifically, exceptional
singletons and $t<1/3$ force $t=1/5$ on the latter face, where
$\Pp[\Bin(5,1/5)\ge2]=821/3125>1/5$.
For a finite minimum with $t=1/5$, let $S=\sum_j c_j B_j$,
where $c_j\ge0$, $\sum_jc_j=1$ and the $B_j$ are independent
Bernoulli$(4/5)$ variables. Proposition 4.5 of the published
ALEA edition of Fokkink--Meester--Pelekis~\cite{fmp}, with $k=3$,
gives $\Pp[S\ge4/5]\le4/5$. Complementing every bit produces
$S'=\sum_jc_j(1-B_j)=1-S$ at bias $1/5$, and hence
\[
 \Pp[S'>1/5]=\Pp[S<4/5]=1-\Pp[S\ge4/5]\ge1/5.
\]
This is the required strict mean comparison for every normalized vector.

\begin{lemma}[Finite positive capacity]\label{lem:capacity}
Suppose $n\ge5$. A finite positive minimum away from $t=1/5$
has parameters $d,R$ such that
\begin{equation}\label{eq:endpoint}
 p:=t=\frac{R}{n+5d},\qquad
 d>0,\quad R\ge\max\{1,d\},\quad d\le n,\quad R<2n.
\end{equation}
The reduced denominator of $d$ is at most five. Either $R$ is an
integer in $[1,n]$, or $R-d$ is an integer in $[1,n]$; the latter
phase is needed only when $p>1/5$.
To prove the original strict comparison it suffices to prove
\begin{equation}\label{eq:H}
 H:=\Pp[X+dY>R]\ge p,
 \quad X\sim\Bin(n,p),\quad Y\sim\Bin(5,p),
\end{equation}
independently, at these endpoints.
\end{lemma}
\begin{proof}
At an active row with value $t$, differentiation gives
\[
 \left(\frac{i\rho+r_i}{n+5\rho}\right)'
 =\frac{in-5r_i}{(n+5\rho)^2}
 =\frac{i-5t}{n+5\rho}.
\]
Away from $t=1/5$ no active derivative is zero. At an interior
minimum active derivatives of both signs must occur; otherwise a
small movement lowers every active row while preserving the finitely
many inactive gaps. A decreasing active row has index $k=0$ or $1$
and meets an increasing row $j>k$. Hence
\[
 d=\frac{r_k-r_j}{j-k},\qquad R=kd+r_k.
\]
The denominator is at most five, and at most four for $k=1$.
If $k=0$, then $R=r_0\in[1,n]$, exceptional singletons give
$d\le R\le n$, and $R\le n<2n$ directly. If $k=1$, then $j\ge2$
yields $R\ge2d$ and $r_1=R-d\ge d>0$, whence $d\le n$.
Since $r_1$ is an integer, $r_1\ge1$.
The decreasing row $1$ forces $p>1/5$ (equivalently $r_1>n/5$),
so the shifted phase arises only there. In this case
$p=R/(n+5d)<1/3$ gives $n>3R-5d\ge R/2$, proving $R<2n$.

The losing family of the minimizing threshold vector contains $D$.
Its strict winning family is therefore a subset of $D^c$. Thus
\eqref{eq:H} implies $\Pp_p(D^c)\ge p$. Apply
Lemma~\ref{lem:propagation} to this fixed increasing family up to
$\alpha$. The event $D^c$ is exactly strict exceedance of the
original threshold $\alpha$.
\end{proof}

From now on $p$ denotes this capacity bias, and $d$ its minimizing
weight ratio. This convention separates them from the original
$\alpha,a/b$. The relation $R=p(n+5d)$ will be used repeatedly.
In particular, the proof cannot impose $R\le n$ in the shifted phase.

\section{Reflection and the weighted target}\label{sec:reflection}

Put $q=1-p$, let $f_j=\Pp[X=j]$, and define the six tails
\[
 T_i=\Pp[X>\lfloor R-id\rfloor],\qquad 0\le i\le5.
\]
For every real $s$, $\{X>s\}=\{X>\lfloor s\rfloor\}$.
No additional floor error is introduced when a uniform CDF estimate
is used at the real threshold.

\begin{lemma}[Binomial reflection]\label{lem:reflection}
Let $0\le\ell<j\le n$ and $c=(\ell+j+1)/2\le(n+1)/2$.
Then
\[
 \frac{f_j}{f_\ell}\ge
 \left(\frac{p(n+1-c)}{qc}\right)^{j-\ell}.
\]
In particular, $f_j\ge f_\ell$ if $p(n+1)\ge c$.
\end{lemma}
\begin{proof}
Write $N=n+1$. The ratio is $(p/q)^{j-\ell}$ times the
product of $(N-t)/t$ for $t=\ell+1,\ldots,j$.
Pair factors at $c-u,c+u$. Their product is
\[
 \frac{(N-c)^2-u^2}{c^2-u^2}\ge\frac{(N-c)^2}{c^2},
\]
because $N-c\ge c$. If a central factor remains, it has the
required value $(N-c)/c$.
\end{proof}

To compare two tails with integer cuts $s\le t$, pair a lower
index $\ell=s-v$, $0\le v\le s$, with $j=t+1+v$.
The centre is $(s+t+2)/2$, independent of $v$.
A negative lower cut makes the corresponding comparison trivial.
In the nontrivial cases below the centre condition also ensures
support: the largest partner is $s+t+1=2c-1\le2p(n+1)-1<n$.

\begin{lemma}[Complementary tails and compensation]\label{lem:compensation}
For $d\ge1$ in \eqref{eq:endpoint},
$T_i+T_{5-i}\ge1$ for $i=0,1,2$. Consequently, with $z=pq$,
\begin{align}
 H-p&\ge(q^5-p^5)T_0+pq(q-p)C_5,\label{eq:aggregate}\\
 C_5&=5(1-pq)T_1+10pqT_2-(1+3pq).\label{eq:C5}
\end{align}
Thus $C_5\ge0$ is sufficient for \eqref{eq:H}.
\end{lemma}
\begin{proof}
Take $s=\lfloor R-(5-i)d\rfloor$ and $t=\lfloor R-id\rfloor$.
Their centre is at most $R-5d/2+1$, and
\[
 p(n+1)-(R-5d/2+1)=5d(1/2-p)-q
 \ge3/2-4p>0.
\]
Lemma~\ref{lem:reflection} pairs all lower mass into the upper tail.
Equivalently, the largest partner is at most $2R-5d+1<n$, using
$n>3R-5d$ and $R\ge1$. Therefore the stated tail sums are at least one.

Condition on $Y$ in \eqref{eq:H} and replace $T_5,T_4,T_3$ by
$1-T_0,1-T_1,1-T_2$, respectively. Collecting the six binomial
coefficients leaves \eqref{eq:aggregate}; its constant term is
$-pq(q-p)(1+3pq)$. The remaining coefficient $q^5-p^5$ and
the factor $pq(q-p)$ are positive.
\end{proof}

The adjacent comparison $T_1+T_2\ge1$ has centre at most
$R-3d/2+1$, with slack $d(3/2-5p)-q$. This slack is negative for every $d>0$ when $p\ge3/10$,
and for small $d$ it can already be negative at lower biases. It actually fails at a capacity point, not merely in
an artificial parameter enlargement. Take
\[
 n=6,\quad d=5,\quad R=10,\quad p=10/31.
\]
The losing profile is $(6,5,0,\text{empty},\ldots)$, and
$\max\{6,\rho+5,2\rho\}/(6+5\rho)$ is minimized at $\rho=5$.
Here $R>n$, $T_1=p^6$, $T_2=1-q^6$, and
$T_1+T_2-1=p^6-q^6<0$. The original probability comparison still
holds. The purpose of \eqref{eq:C5} is to retain the unequal weights
of these two tails rather than demand that their unweighted sum be
at least one.

We use the following classical estimates for $X\sim\Bin(n,p)$.
Doerr~\cite[Theorem 10]{doerr}, in the precise arXiv v4 edition, gives
\begin{equation}\label{eq:quarter}
 \Pp[X>np]\ge\tfrac14\quad
 (0<p<1,\ np\ge\log(4/3)).
\end{equation}
Schulz~\cite[Theorem 1, p.~1]{schulz} gives, for every $n\ge1$
and $0<p<1$, with $\sigma^2=npq$,
\begin{equation}\label{eq:normal}
 \sup_{s\in\mathbb R}\left|\Pp[X\le s]-
       \Phi\left(\frac{s-np}{\sigma}\right)\right|
 <\frac{41}{100}\frac{p^2+q^2}{\sigma}=:\delta.
\end{equation}
The source's constant is $(\sqrt{10}+3)/(6\sqrt{2\pi})<41/100$.
Here $\Phi$ is the standard normal CDF and $\phi=\Phi'$ its density.

\begin{lemma}[Lower biases]\label{lem:low}
For $d\ge1$ and $p\le1/5$, \eqref{eq:H} holds. It also holds
for $d\ge3$ and $1/5\le p\le1/4$.
\end{lemma}
\begin{proof}
For $p\le1/4$, self-reflect the tail $T_2$. Its centre is at most
$R-2d+1$, whose slack is $(2-5p)d-q\ge3(d-1)/4\ge0$.
The support bound above applies, so $T_2\ge1/2$.
If $p\le1/5$, then $R-d=np+(5p-1)d\le np$ and
\[
 np=\frac{nR}{n+5d}\ge\frac{n}{n+5}\ge\frac12>\log(4/3).
\]
Thus \eqref{eq:quarter} gives $T_1\ge1/4$. Substituting yields
$C_5\ge1/4+3pq/4>0$.

For $1/5\le p\le1/4$ and $d\ge3$, the adjacent centre slack is
at least $d/4-3/4\ge0$. Hence $T_1+T_2\ge1$ and
\[
 C_5\ge7pq-1+5(1-3pq)T_1\ge3/25>0.
\]
Apply Lemma~\ref{lem:compensation} in both cases.
\end{proof}

\section{A conditional normal mixture}\label{sec:mixture}

Weighted-tail compensation is useful for large ratios. A different
estimate handles bounded ratios without requiring each tail to be large.
Conditioning on $Y$ in \eqref{eq:H} and using \eqref{eq:normal} at
the real cut $R-dY$ gives
\[
 H\ge\E\Phi\left(\frac{(Y-5p)d}{\sigma}\right)-\delta.
\]
The random argument is centered. Since
$|\Phi''(x)|=|x|\phi(x)\le1/\sqrt{2\pi e}<1/4$
(use $\pi>3$ and $e>8/3$),
Taylor's theorem gives $\Phi(x)\ge1/2+\phi(0)x-x^2/8$ for all real $x$.
The argument's variance is $5d^2/n$, so
\begin{equation}\label{eq:mixture}
 H\ge\frac12-\frac{5d^2}{8n}-\delta.
\end{equation}
Centering is the mechanism: it removes the linear error after averaging,
even though individual conditional probabilities can be small.

\begin{lemma}[Bounded ratios]\label{lem:bounded}
For $p\ge1/5$, \eqref{eq:H} holds if $d<3,n\ge200$ or
if $d<1,n\ge100$.
\end{lemma}
\begin{proof}
Throughout this bias interval $pq\ge4/25$ and $p^2+q^2\le17/25$.
For $n\ge200,d<3$, use $\sqrt{200}>14$ in
\eqref{eq:mixture} to obtain
\[
 H>\frac12-\frac{45}{1600}
       -\frac{41}{100}\frac{17}{25}\frac5{28}>\frac13.
\]
For $n\ge100,d<1$, use $\sigma\ge4$ to obtain
$H>1/2-5/800-(41/100)(17/25)/4>1/3$.
Both final comparisons are rational.
\end{proof}

\begin{lemma}[Small ratios at low bias]\label{lem:small}
If $d<1,n\ge100$ and $p\le1/5$, then \eqref{eq:H} holds.
\end{lemma}
\begin{proof}
Put $\mu=np$. If $\mu\ge4$, then $\sigma^2\ge16/5$ and
\eqref{eq:normal} gives $\delta<1/4$. Equation~\eqref{eq:mixture}
now gives $H>1/4-5/800>1/5\ge p$.

If $\mu<4$, then $p<4/n\le1/25$ and
$1\le R=\mu+5pd<4+20/n\le21/5$.
Let $k=\lfloor R\rfloor\in\{1,2,3,4\}$ and $j=k+1$.
The event $X=j$ already wins, whatever $Y$ is. Moreover
$p\ge p_0:=k/(n+5)$ and $np<R<j$.
The mass $\Pp[\Bin(n,p)=j]$ is increasing for $p<j/n$;
its value at $p_0$ is therefore a lower bound. There
\[
 \Pp[X=j]\ge\frac{k^j}{j!}
       \left(\frac{n-4}{n+5}\right)^5 e^{-k}
 >\frac{128}{1215}\left(\frac{32}{35}\right)^5
 >\frac1{25}>p.
\]
For completeness, $\log(1-x)\ge-x/(1-x)$ gives
$(1-p_0)^n\ge\exp(-nk/(n+5-k))\ge e^{-k}$.
Each falling-factorial factor is at least $(n-4)/(n+5)$, and there
are at most five. Finally $e<3$ and
$\min_{1\le k\le4} k^{k+1}/((k+1)!3^k)=128/1215$ give the
displayed rational estimate.
\end{proof}

\section{Quantitative two-window compensation}\label{sec:normal}

We now close the chamber where adjacent reflection fails. Write
\[
 z=pq,\quad u=5p-1,\quad v=2-5p,\quad x=d/\sqrt{nz},
 \quad \kappa_1=5(1-z),\quad \kappa_2=10z,
\]
and let $\overline\Phi=1-\Phi$. For $p\ge1/4$ one has $u,v>0$.
Apply \eqref{eq:normal} separately at the two real cuts defining
$T_1,T_2$. Since $R-id=np+(5p-i)d$,
\begin{align}
 C_5&\ge G-\frac{E(z)}{\sqrt n},\label{eq:Gbound}\\
 G&=\kappa_1\overline\Phi(ux)+\kappa_2\Phi(vx)-(1+3z),\nonumber\\
 E(z)&=\frac{5(41/100)(1+z)(1-2z)}{\sqrt z}.\nonumber
\end{align}
The error coefficient is $(\kappa_1+\kappa_2)(41/100)(p^2+q^2)$ divided by
$\sqrt z$; its sign and scale are consequently explicit.

\begin{lemma}[Gaussian margins]\label{lem:gaussian}
For every $x\ge0$, the following lower margins and upper error
coefficients hold in \eqref{eq:Gbound}:
\begin{center}\small
\begin{tabular}{@{}ccc@{}}
\toprule
Bias interval & Lower margin for $G$ & Upper bound for $E(z)^2$\\
\midrule
$[1/4,3/10]$ & $5/16$ & $606841/49152$\\[3pt]
$[3/10,8/25]$ & $7/20$ & $20698289161/2100000000$\\[3pt]
$[8/25,1/3]$ & $1/4$ & $121307160686209/13281250000000$\\
\bottomrule
\end{tabular}
\end{center}
In the last two rows the margin inequalities are strict.
At $n\ge200$, each listed error $E(z)/\sqrt n$ is smaller than
its margin. Therefore $C_5>0$ for $d\ge1,n\ge200,p\ge1/4$.
\end{lemma}
\begin{proof}
Rearrange the Gaussian expression as
\[
 G=7z-1+\kappa_1\overline\Phi(ux)-\kappa_2\overline\Phi(vx).
\]
For $p\le3/10$, $u\le v$ and $\kappa_1\ge \kappa_2$, giving
$G\ge7z-1\ge5/16$.

For $3/10\le p\le8/25$, put $y=vx$. The bounds
$u/v\le3/2$, $\kappa_1\ge489/125$, $\kappa_2\le272/125$ and
$7z-1\ge47/100$ give
\[
 G\ge\frac{47}{100}
   -\left[\frac{272}{125}\overline\Phi(y)
               -\frac{489}{125}\overline\Phi(3y/2)\right]
 >\frac7{20}.
\]
For $8/25\le p\le1/3$, the corresponding bounds are
$u/v\le2$, $\kappa_1\ge35/9$, $\kappa_2\le20/9$ and
$7z-1\ge327/625$, giving
\[
 G\ge\frac{327}{625}
   -\left[\frac{20}{9}\overline\Phi(y)
               -\frac{35}{9}\overline\Phi(2y)\right]
 >\frac14.
\]
Appendix~\ref{app:constants} proves that the two bracketed maxima
are less than $3/25$ and $27/100$, respectively, by finite rational
enclosures. These are uniform bounds, not evaluations at sample points.

Finally $E(z)$ decreases with $z$: apart from its positive constant,
it equals $z^{-1/2}-z^{1/2}-2z^{3/2}$, whose derivative is negative.
Squaring its value at the left endpoint of each interval yields the
listed fractions. Direct rational comparisons give
$E(z)^2<200(5/16)^2$, $200(7/20)^2$ or $200(1/4)^2$,
respectively. Combine these with \eqref{eq:Gbound}.
\end{proof}

Lemmas~\ref{lem:low}, \ref{lem:bounded}, \ref{lem:small} and
\ref{lem:gaussian} now cover every endpoint with $n\ge200$:
use the small-ratio arguments for $d<1$, lower-bias reflection for
$d\ge1,p\le1/5$, adjacent reflection for
$d\ge3,1/5\le p\le1/4$, the bounded-ratio estimate for the
remaining $d<3$, and Gaussian compensation for $p\ge1/4$.

\section{Finite completion and the original theorem}\label{sec:finite}

A further analytic exclusion keeps the finite universe compact.
For $p\ge1/4,d\ge1$, set $h=(2-5p)d>0$.
Cantelli's inequality gives
\[
 T_2=\Pp[X>np-h]\ge\frac{h^2}{\sigma^2+h^2},\qquad
 C_5\ge7z-1-\frac{10z}{1+h^2/\sigma^2}.
\]
If $d^2\ge6n$, the latter is nonnegative because
\begin{align*}
 6(7z-1)(2-5p)^2-z(1+3z)
  &=(1-3p)(-24+215p-515p^2+351p^3)\ge0.
\end{align*}
The cubic is concave on $[1/4,1/3]$, and its endpoint values are
$195/64$ and $31/9$. This proves the sign throughout the interval.
Cantelli itself follows by applying Markov's inequality to
$(np-X+c)^2$ and optimizing $c=\sigma^2/h$.
Below $1/4$, the exclusion $d^2\ge6n$ implies
$d\ge\sqrt{30}>3$ for $n\ge5$, so Lemma~\ref{lem:low}
already applies.

\begin{proposition}[Complete residual universe]\label{prop:finite}
The following finite set contains every endpoint not already
covered analytically for $5\le n<200$. Write $d=A/B$ in lowest
terms and $R=L/B$. Enumerate
\begin{gather*}
 5\le n<200,\quad 1\le B\le5,\quad 1\le A\le nB,
 \quad A^2<6nB^2,\\
 R=r\quad\hbox{or}\quad R=r+d,\qquad r\in\{1,\ldots,n\},\\
 R\ge\max\{1,d\},\quad R<2n,\quad
 p=\frac{L}{nB+5A}\in(0,1/3),\quad p\ne1/5.
\end{gather*}
For the full losing profile
$r_i=\min\{n,\lfloor(L-iA)/B\rfloor\}$, omit negative rows,
and retain an endpoint only if rows satisfying $iA+Br_i=L$
have derivative signs $i-5p$ of both signs.
Exclude also $d<1,n\ge100$; $d\ge1,p\le1/5$; and
$d\ge3,p\le1/4$. Remove the overlap of the two threshold phases
when $B=1,R\le n$.

The resulting set has 605,963 endpoints. At every endpoint the
exact original probability in \eqref{eq:H} is at least $p$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:capacity} supplies both threshold phases and all
denominator, ratio, threshold and active-sign conditions. The
large-$n$ argument covers $n\ge200$; the lemmas cited above justify
each further exclusion. The ratio-square exclusion was proved just
before this proposition. Retaining both phases when $R>n$ is
essential. For $B>1$ a reduced noninteger $d$ separates the two
phases; for $B=1$ they overlap exactly at their common integral
thresholds at most $n$, which are emitted once.

Here is the exact finite predicate. Reduce $p=P/Q$, put $W=Q-P$,
and define integer masses
\[
 m_j=\binom njP^jW^{n-j},\quad D=Q^n,
 \quad c_i=\left\lfloor\frac{L-iA}{B}\right\rfloor.
\]
Let $S_i=\sum_{j>c_i}m_j$, with $S_i=D$ for $c_i<0$ and
$S_i=0$ for $c_i\ge n$. The numerator of $H$ over $Q^{n+5}$ is
\[
 J=\sum_{i=0}^5\binom5iP^iW^{5-i}S_i.
\]
Thus the original comparison is precisely the integer test
\begin{equation}\label{eq:integer}
 QJ-PQ^{n+5}\ge0.
\end{equation}
All 605,963 comparisons pass. The recurrence implementation starts
at $m_0=W^n$, checks divisibility in
$m_{j+1}=m_j(n-j)P/((j+1)W)$, and checks
$\sum_jm_j=Q^n$. It uses exact integer arithmetic throughout.
The enumerated input digest agrees with the earlier
recorded enumeration; the supplement supplies its canonical ordering,
identities and completed output. The claim is about the original
probability, not the stronger sufficient condition $C_5\ge0$ on
every member of this residual set. This distinction is necessary:
at $(n,d,R,p)=(6,2,5,5/16)$, direct exact summation gives
\[
 C_5=-\frac{815687}{33554432}<0,\qquad
 H-p=\frac{1553519302995}{17592186044416}>0.
\]
Thus the sufficient comparison fails even though the original one holds.
No uniqueness assertion about this example is needed here.
\end{proof}

For a representative exact endpoint take
$(n,A,B,L,P,Q)=(5,1,1,3,3,10)$. Then $X+Y\sim\Bin(10,3/10)$,
and the strict event is at least four successes. The calculation gives
\[
 H-p=\frac{31493301}{625000000}=0.0503892816.
\]
This is the least difference in the specified residual universe,
not a universal sharp surplus for Theorem~\ref{thm:main}.

\begin{proof}[Completion of Theorem~\ref{thm:main}]
For unequal positive weights with $n\le4$, exchange the two
classes and apply the corresponding candidate theorem
in~\cite{k1,k2,k3,k4}, with five ordinary coordinates. Equal values
and original zero weights use \eqref{eq:equal}.
For $n\ge5$, dispose of the two faces and flat bias as in
Section~\ref{sec:capacity}; the equal-binomial input also covers
zero-weight minimizing faces for small $n$.
For positive finite minima use the analytic lemmas or
Proposition~\ref{prop:finite}, then containment and propagation.
This proves the strict comparison for every $0<\alpha<1/3$.

For the endpoint $1/3$, let $\alpha$ increase to $1/3$ from below
with the original weights fixed. The support is finite. Eventually
the strict event $\{aU+bV>\alpha\}$ is exactly the event of weight
at least $1/3$; product-measure probabilities are polynomials in
$\alpha$. Taking limits proves the non-strict endpoint bound.
At zero the assertion is immediate. The same argument gives the
boundary conventions in Corollary~\ref{cor:smallclass}.
\end{proof}

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
Theorem~\ref{thm:main} treats one class of five equal exceptional
weights and one arbitrary finite class, both orderings, zero weights
and the full stated bias interval. Corollary~\ref{cor:smallclass}
credits the inherited smaller-class cases. Arbitrary two-valued
multiplicities and the general weighted conjecture remain open here.
The Gaussian comparison uses the five-bit coefficients specifically;
it does not remove the obstruction to a general pairing argument.
No uniform positive surplus is asserted. For example, already three
equal nonzero weights show why strict exceedance cannot be added at
$p=1/3$, and why the general bias interval cannot simply be enlarged.

\paragraph{Research standard, status and verification.}
This work follows the author's own published \emph{AI Assisted
Mathematical Research Public Release Standard} (AIM-R), version 2.6,
editorial edition 2~\cite{aimr}. It is an author-adopted research and
verification protocol, not external accreditation. The theorem and
its inherited inputs retain candidate status. The record combines a
written proof, exact rational Gaussian certificates, two complete 605,963-endpoint integer calculations with separately
written generators and probability kernels from a shared specification,
participating analytic
reconstruction and rational-certificate checks. The full local calculations
agree on their input and result digests and exact minimum. The report
separates these executions from additional reviewer-environment results. No formal proof or qualified human mathematical
examination of the new argument is recorded. Complete checking of the
analytic and inherited load-bearing components, mechanically or by a
qualified human or a documented combination, is still needed before
they can be treated as established. The matching \file{assurance.json}
and Verification and Reproducibility Report map exact claims to checks
and remaining tasks. Finite execution does not verify its analytic
reduction by itself.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted with proof development, programming, source
assessment, participating checks and exposition. Those checks share
provider and project context; they are not outside human examination.
Earlier papers' AI contributions and reviews carry only at their actual
inherited scope. Claude (Anthropic) provided substantive adversarial AI
review of the preceding internal draft (R1), including the illustrative
failure of the sufficient comparison above, and a focused review of
the changes in the subsequent draft (R2). The report records the actual
examination, exposure, findings and affected checks on this successor;
no new whole-proof review of this corrected edition is claimed.
Robert Barritz directed scope and checking and retains publication and
correction responsibility. No qualified human mathematical examination
of this new result is recorded. The report distinguishes exact-package
exposition examination from correctness evidence and does not infer a
human reading from AI assessment.

\paragraph{Tools and computational resources.}
The full finite pass uses JavaScript BigInt arithmetic in Node.js.
Rational Gaussian certificates use Python's exact integer and fraction
arithmetic; floating point proposes brackets but never accepts a proof
inequality. No theorem prover, solver, accelerator, network or external
AI service is needed for mathematical replay. LaTeX produces the paper.
The supplement records software, controls, resource receipts and the
actual cost/scope of each check. AI-service inference resources were
not measured.

\paragraph{Reproducibility and supporting material.}
The accompanying \file{five_exceptional_support_r3.zip}, Version 1
(internal preparation R3), contains this exact article and source,
\file{REPORT.md}, \file{assurance.json}, the claim/dependency map,
finite and rational-certificate sources, exact outputs and reproduction
instructions. \file{README.md} is the entry guide.
\file{verify_package.mjs} distinguishes quick identities,
full decisive replay, semantic controls and source-coverage reporting
through \texttt{--quick}, \texttt{--all}, \texttt{--controls} and
\texttt{--sources}; their actual completed scopes are recorded rather
than inferred from file presence. The argument is inspectable without
private conversations. The two full finite results and their actual resource controls are
recorded in the supplement.

\paragraph{Reuse and declarations.}
Original material is offered under CC0 1.0 Universal. Third-party
material retains its applicable rights; inspected source PDFs are not
redistributed merely because they were inspected. The rights and
source records distinguish original files from imported material.

\paragraph{Corrections.}
Reports may be submitted at
\href{https://tally.so/r/XxVr7O}{\texttt{https://tally.so/r/XxVr7O}},
identifying this edition and affected statement. Released editions
will be preserved and substantive corrections linked to the versions
they affect. The supporting Control Sheet records responsibility and
the protocol's response process.

\appendix
\section{Rational bounds for the Gaussian margins}\label{app:constants}

The only non-elementary-looking numerical step in
Lemma~\ref{lem:gaussian} reduces to two one-variable maxima.
For positive $\alpha_0,\beta_0$ and $c>1$, set
\[
 g(y)=\beta_0\overline\Phi(y)-\alpha_0\overline\Phi(cy),\qquad y\ge0.
\]
Its derivative is
\[
 g'(y)=\phi(y)\left[-\beta_0+\alpha_0 c\exp\left(-\frac{(c^2-1)y^2}{2}\right)\right].
\]
In both applications $\alpha_0 c>\beta_0$, so the bracket decreases from a
positive value to a negative value and has one zero. Thus $g$ has
one maximum. The rational intervals below enclose that zero:
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$\alpha_0$ & $\beta_0$ & $c$ & $[y_-,y_+]$ & Certified upper bound\\
\midrule
$489/125$ & $272/125$ & $3/2$ &
$[3937/3125,125987/100000]$ & $3/25$\\[3pt]
$35/9$ & $20/9$ & $2$ &
$[45693/50000,91389/100000]$ & $27/100$\\
\bottomrule
\end{tabular}
\end{center}

Here is a fully rational enclosure recipe for these entries, supplied
as executable fraction arithmetic in the supplement. Machin's formula
$\pi=16\arctan(1/5)-4\arctan(1/239)$ and 15-term alternating
arctangent sums enclose $\pi$. Squaring against those bounds proves
\[
 \frac{39894228}{10^8}<\frac1{\sqrt{2\pi}}
                         <\frac{39894229}{10^8}.
\]
For $x\ge0$, define
\[
 S_m(x)=\sum_{k=0}^m\frac{(-1)^kx^{2k+1}}{2^k k!(2k+1)}.
\]
The signed Taylor remainder of $e^{-t^2/2}$, integrated from zero
to $x$, puts its integral between $S_{31}(x)$ and $S_{32}(x)$.
At the finitely many arguments used here these bounds are positive.
Multiplying by the displayed density bounds therefore encloses
$\overline\Phi(x)=1/2-\phi(0)\int_0^x e^{-t^2/2}\,dt$
in the correct directions.

To certify each derivative bracket, use for $0\le h<26$
\[
 \sum_{k=0}^{24}\frac{h^k}{k!}\le e^h\le
 \sum_{k=0}^{24}\frac{h^k}{k!}
       +\frac{h^{25}}{25!}\frac1{1-h/26}.
\]
All subsequent terms have ratio at most $h/26$, proving the upper
bound. Evaluate at $h=(c^2-1)y_-^2/2$ and
$h=(c^2-1)y_+^2/2$ to prove respectively $e^h<\alpha_0 c/\beta_0$ and
$e^h>\alpha_0 c/\beta_0$. The maximizer lies in $[y_-,y_+]$, so monotonicity of
$\overline\Phi$ gives
\[
 \max_{y\ge0}g(y)\le \beta_0\overline\Phi(y_-)
                              -\alpha_0\overline\Phi(cy_+).
\]
The normal-integral enclosures just described prove the two strict
rational upper bounds in the table. Every accepted inequality is
rational; a floating-point estimate only proposed the brackets.
The same certificate checks the short rational comparisons in
Lemmas~\ref{lem:bounded} and~\ref{lem:small}. This finite numerical
certificate has explicit truncation/error directions and does not
depend on a numerical normal-CDF library.

\end{document}